\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.8in,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={The two-prime conjecture for S-Diophantine quadruples},
  pdfauthor={Zhaopeng Ding},
  pdfsubject={Elementary number theory and Diophantine equations},
  pdfkeywords={S-Diophantine quadruples, S-units, prime divisors, valuations}
}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}

\title[The two-prime conjecture for $S$-Diophantine quadruples]%
  {\large The two-prime conjecture for\\ $S$-Diophantine quadruples}
\author[Z. Ding]{Zhaopeng Ding}
\address{Department of Cryptography Science and Technology,\newline
  Beijing Electronic Science and Technology Institute,
  Beijing 100070, China}
\email{\href{mailto:16678784491@163.com}{16678784491@163.com}}

\urladdr{\href{https://orcid.org/0009-0003-8821-7684}{0009-0003-8821-7684}}

\begin{document}

\begin{abstract}
In 2013, Szalay and Ziegler conjectured that no $S$-Diophantine
quadruple exists when $S$ consists of two primes. We give an elementary
proof of this conjecture. More generally, let $a<b<c<d$ be positive
integers. We prove that if $ad+1$, $bd+1$, $cd+1$ and $bc+1$ are
divided by any common positive divisor, then the product of the four
quotients has at least three distinct prime divisors.
\end{abstract}

\maketitle

\section{Introduction}

Let $\omega(n)$ denote the number of distinct prime divisors of a
positive integer $n$, with $\omega(1)=0$. For a finite set $A$ of
positive integers, put
\[
  \Pi(A)=\prod_{\substack{x,y\in A\\ x<y}}(xy+1).
\]
In 1996, Gy\H{o}ry, S\'ark\"ozy and Stewart \cite[Corollary~2]{GSS}
proved that there is an effectively computable absolute constant $C>0$
such that
\[
  \omega(\Pi(A))>C\log |A|
\]
whenever $|A|\ge 2$. Thus, if $\omega(\Pi(A))\le k$, then $|A|$ is
bounded in terms of $k$ alone. For a given positive integer $k$, how
large can such a set $A$ be?

In 2013, Szalay and Ziegler \cite{SZ13} introduced an $S$-unit variant
of the classical Diophantine $m$-tuple problem. Let $S$ be a finite set
of primes. An $m$-tuple $(a_1,\ldots,a_m)$ of distinct positive integers
is called an \emph{$S$-Diophantine $m$-tuple} if, for every
$1\le i<j\le m$, all prime divisors of $a_i a_j+1$ lie in $S$.
For $A=\{a_1,\ldots,a_m\}$, the smallest such $S$ is precisely the
set of prime divisors of $\Pi(A)$. Thus $\omega(\Pi(A))\le k$ if and
only if $(a_1,\ldots,a_m)$ is $S$-Diophantine for some set $S$ of at
most $k$ primes.

When $|S|=1$, no $S$-Diophantine triple exists
\cite[Corollary~2]{SZ13}. Two primes suffice for a triple.
For instance, $(1,3,5)$ is a $\{2,3\}$-Diophantine triple, since
$1\cdot 3+1=4$, $1\cdot 5+1=6$ and $3\cdot 5+1=16$.
Do two primes ever suffice for a quadruple? Szalay and Ziegler
\cite[Conjecture~1]{SZ13} conjectured that there are at most finitely
many pairs of primes $p<q$ for which a $\{p,q\}$-Diophantine quadruple
exists. In its strong form, their conjecture asserts that there are no
such pairs. Equivalently, for every four-element set $A$ of positive
integers,
\[
  \omega(\Pi(A))\ge 3.
\]

Let $p<q$ be primes and set $S=\{p,q\}$. Szalay and Ziegler proved that no
$S$-Diophantine quadruple exists if $p\equiv q\equiv 3\pmod 4$
\cite{SZ80} or if $q<10^5$ \cite{SZ15}. For $p=2$, they extended the
range to $q<10^9$ \cite{SZ15}. In 2019, Luca \cite{Luca} proved the
finiteness assertion for pairs of twin primes, and Ziegler
\cite[Theorem~1.2]{Z19} proved nonexistence for $p\in\{2,3\}$ and $q>3$.

In 2025, Ziegler \cite[Theorem~1]{Z25} proved by elementary means that
no such quadruple exists if at least one of the two primes is congruent
to $3$ modulo~$4$. In view of these results, it remained to treat the
case $p\equiv q\equiv 1\pmod 4$.

We prove the strong form of the conjecture by an elementary argument
that applies to all pairs of primes. In fact, for $A=\{a,b,c,d\}$
with $a<b<c<d$, only four of the six factors of $\Pi(A)$ are needed,
namely the three involving $d$ and the factor $bc+1$. We may even
divide all four by any common positive divisor before counting primes.

\begin{theorem}\label{thm:main}
Let $a<b<c<d$ be positive integers. For every positive integer $H$
such that
\[
 H\mid\gcd(ad+1,bd+1,cd+1,bc+1),
\]
we have
\begin{equation}\label{eq:main}
 \omega\!\left(\frac{(ad+1)(bd+1)(cd+1)(bc+1)}{H^4}\right)\ge 3.
\end{equation}
\end{theorem}

Taking $H=1$ in Theorem~\ref{thm:main} gives the strong form of
the conjecture of Szalay and Ziegler \cite[Conjecture~1]{SZ13}.

\begin{corollary}\label{cor:two}
For any two distinct primes $p$ and $q$, there is no
$\{p,q\}$-Diophantine quadruple.
\end{corollary}

If $B\subseteq A$, then $\Pi(B)\mid\Pi(A)$. Thus
Corollary~\ref{cor:two} rules out $\omega(\Pi(A))\le 2$ for every
$A$ with $|A|\ge 4$. Together with the example $(1,3,5)$, this gives
\[
  \max\{\,|A|:\omega(\Pi(A))\le 2\,\}=3.
\]
In the notation of Szalay and Ziegler \cite[Section~7]{SZ13}, let
$s(k)$ be the least positive integer $m$ for which no set $S$ of $k$
primes admits an $S$-Diophantine $m$-tuple. We have thus shown that
$s(2)=4$, answering the first part of their Question~2.

The proof hinges on two incompatible bounds for $d$. Suppose that,
after division by $H$, the three factors involving $d$ together have
at most two distinct prime divisors. We show that the ordering of
their valuations at these primes forces
\[
  (ad+1)^2\mid(bd+1)(cd+1),
\]
which implies $d<b+c$. If the fourth quotient $(bc+1)/H$ introduces
no new prime divisor, its common divisors with $(bd+1)/H$ and
$(cd+1)/H$ force $d>b+c$.

\section{Proof of the main theorem}

For a prime $\ell$ and a positive integer $n$, let $\nu_\ell(n)$
denote the $\ell$-adic valuation of $n$ and put
$n_\ell=\ell^{\nu_\ell(n)}$. Let $a<b<c<d$ be positive integers
and write
\[
  u=ad+1,\qquad v=bd+1,\qquad w=cd+1.
\]
Let $H$ be any positive common divisor of $u,v,w$ and set
\[
  U=\frac{u}{H},\qquad V=\frac{v}{H},\qquad W=\frac{w}{H}.
\]
For positive integers $i,j,z$ with $i<j$, the identity
$j(iz+1)-i(jz+1)=j-i$ gives
\begin{equation}\label{eq:gcd}
  \gcd(iz+1,jz+1)\mid j-i.
\end{equation}
In particular,
\[
 \gcd(u,v)\mid b-a,\qquad
 \gcd(u,w)\mid c-a,\qquad
 \gcd(v,w)\mid c-b.
\]
The greatest common divisor of any two of $u,v,w$ is therefore less
than $d$. Since each of $u,v,w$ exceeds $d$, none divides another.
The same holds for $U,V,W$.

The key observation is that if all prime divisors of $UVW$ lie in
$\{p,q\}$, then $U$, the smallest quotient, occupies the middle
position in both the $p$-adic and the $q$-adic orderings.

\begin{lemma}\label{lem:order}
Let $p$ and $q$ be distinct primes. Suppose that every prime divisor
of $UVW$ belongs to $\{p,q\}$. Interchanging $p$ and $q$ if necessary,
we have
\begin{equation}\label{eq:order}
  V_p>U_p>W_p,\qquad W_q>U_q>V_q.
\end{equation}
Moreover,
\begin{equation}\label{eq:key}
  V_p>d,\qquad W_q>d,\qquad u^2\mid vw.
\end{equation}
\end{lemma}

\begin{proof}
For $M,N\in\{U,V,W\}$, we have $M=M_pM_q$ and $N=N_pN_q$. Hence
\[
 M\mid N\quad\Longleftrightarrow\quad M_p\le N_p\ \text{and}\ M_q\le N_q.
\]
Since none of $U,V,W$ divides another, their $p$-adic valuations
are pairwise distinct, and the $q$-adic valuations occur in the
opposite order. Arranging $U,V,W$ as $L,B,R$ in order of increasing
$p$-adic valuation, we obtain
\[
 L_p<B_p<R_p,\qquad L_q>B_q>R_q.
\]
It follows that $B_q\mid\gcd(L,B)$ and $B_p\mid\gcd(B,R)$. Since
$B=B_pB_q$, we obtain
\begin{equation}\label{eq:middle}
 B\mid\gcd(L,B)\gcd(B,R).
\end{equation}

We first show that $B=U$. If $B=V$, then \eqref{eq:middle} gives
\[
 V\mid\gcd(U,V)\gcd(V,W).
\]
Multiplying both sides by $H^2$ and applying \eqref{eq:gcd}, we get
\[
 Hv=H^2V\mid\gcd(u,v)\gcd(v,w)\mid(b-a)(c-b).
\]
This is impossible since $0<(b-a)(c-b)<bd<v\le Hv$. Similarly,
$B=W$ would imply
\[
 Hw\mid\gcd(u,w)\gcd(v,w)\mid(c-a)(c-b),
\]
contrary to $0<(c-a)(c-b)<cd<w\le Hw$. Thus $B=U$, so
$(L,B,R)$ is either $(W,U,V)$ or $(V,U,W)$. Interchanging $p$ and $q$
in the latter case gives \eqref{eq:order}.

To prove \eqref{eq:key}, let $J=\gcd(U,V)$ and $K=\gcd(U,W)$.
By \eqref{eq:order},
\[
 J=U_pV_q,\qquad K=U_qW_p.
\]
Also, $HJ=\gcd(u,v)\mid b-a$ by \eqref{eq:gcd}, so
$J\le HJ\le b-a<d$. It follows that
\begin{equation}\label{eq:power}
 \frac{V_p}{U_p}=\frac{V}{J}>\frac{V-U}{J}
 =\frac{d(b-a)}{HJ}\ge d>J\ge U_p.
\end{equation}
Since $V_p/U_p$ and $U_p$ are both powers of $p$, \eqref{eq:power}
implies that $U_p$ divides $V_p/U_p$. Hence $U_p^2\mid V_p$ and
$V_p\ge V_p/U_p>d$.

Similarly, $HK=\gcd(u,w)\mid c-a$ gives $K<d$ and
\[
 \frac{W_q}{U_q}=\frac{W}{K}>\frac{W-U}{K}
 =\frac{d(c-a)}{HK}\ge d>K\ge U_q.
\]
Thus $U_q^2\mid W_q$ and $W_q>d$. Consequently,
\[
 U^2=U_p^2U_q^2\mid V_pW_q\mid VW.
\]
Multiplying by $H^2$ yields $u^2\mid vw$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Put $t=bc+1$ and let $H$ now be a positive common divisor of all four
numbers $u,v,w,t$. Define $U,V,W$ as before and put $T=t/H$.
Suppose that \eqref{eq:main} fails, so that $\omega(UVWT)\le 2$.
Choose distinct primes $p,q$ such that every prime divisor of $UVWT$
belongs to $\{p,q\}$. By Lemma~\ref{lem:order}, we may label
the primes so that \eqref{eq:key} holds.

We first show that $d<b+c$. Put $X=b-a$ and $Y=c-a$, so that
$v=u+dX$ and $w=u+dY$. Using $u-ad=1$, we obtain
\[
\begin{aligned}
 vw&=(u+dX)(u+dY)\\
   &=u^2+du(X+Y)+d^2XY\\
   &=u^2+du(u-ad)(X+Y)+d^2XY\\
   &=u^2\bigl(1+d(X+Y)\bigr)-d^2\bigl(au(X+Y)-XY\bigr).
\end{aligned}
\]
Since $u^2\mid vw$, we have $u^2\mid d^2\bigl(au(X+Y)-XY\bigr)$.
As $\gcd(u,d)=\gcd(ad+1,d)=1$, we conclude that
\[
 u^2\mid au(X+Y)-XY.
\]
Moreover, $X>0$ and $0<Y<d<u\le au$, so
\[
 au(X+Y)-XY=X(au-Y)+auY>0.
\]
Thus $au(X+Y)-XY$ is a positive multiple of $u^2$, and hence
\[
 u^2\le au(X+Y)-XY<au(X+Y).
\]
Dividing by $au$ gives $d<u/a<X+Y=b+c-2a$. In particular,
\begin{equation}\label{eq:upper}
 d<b+c.
\end{equation}

We now use the fourth term $t=bc+1$ to show that $d>b+c$.
Applying \eqref{eq:gcd} with $z=b$ and $z=c$, respectively, gives
\begin{equation}\label{eq:fourth}
\begin{aligned}
 H\gcd(T,V)&=\gcd(t,v)\mid d-c,\\
 H\gcd(T,W)&=\gcd(t,w)\mid d-b.
\end{aligned}
\end{equation}
By \eqref{eq:key} and \eqref{eq:fourth},
\[
 \min\{T_p,V_p\}=\bigl(\gcd(T,V)\bigr)_p
 \le \gcd(T,V)\le d-c<d<V_p.
\]
It follows that $T_p<V_p$ and hence $T_p\mid\gcd(T,V)$.
Similarly, $W_q>d$ implies $T_q\mid\gcd(T,W)$.
Applying \eqref{eq:fourth} again gives
\[
 HT_p\mid d-c,\qquad HT_q\mid d-b.
\]
Multiplying and using $T=T_pT_q$, we obtain
\[
 Ht=H^2T=H^2T_pT_q\mid(d-b)(d-c).
\]
Consequently,
\[
 bc+1=t\le Ht\le(d-b)(d-c)=bc+d(d-b-c).
\]
Hence $d(d-b-c)\ge 1$, so $d>b+c$, contradicting \eqref{eq:upper}.
\end{proof}


\begin{thebibliography}{9}
\small
\setlength{\itemsep}{5pt plus 1pt minus 1pt}

\bibitem{GSS}
K.~Gy\H{o}ry, A.~S\'ark\"ozy and C.~L.~Stewart,
\emph{On the number of prime factors of integers of the form $ab+1$},
Acta Arith.~\textbf{74} (1996), 365--385.
\href{https://doi.org/10.4064/aa-74-4-365-385}{\textsc{doi}\,\texttt{10.4064/aa-74-4-365-385}}.

\bibitem{SZ13}
L.~Szalay and V.~Ziegler,
\emph{On an $S$-unit variant of Diophantine $m$-tuples},
Publ. Math. Debrecen~\textbf{83} (2013), 97--121.
\href{https://doi.org/10.5486/PMD.2013.5521}{\textsc{doi}\,\texttt{10.5486/PMD.2013.5521}}.

\bibitem{SZ80}
L.~Szalay and V.~Ziegler,
\emph{$S$-Diophantine quadruples with two primes congruent to $3$ modulo $4$},
Integers~\textbf{13} (2013), Paper No.~A80, 9~pp. \href{https://math.colgate.edu/~integers/n80/n80.pdf}{\textsc{pdf}}.

\bibitem{SZ15}
L.~Szalay and V.~Ziegler,
\emph{$S$-Diophantine quadruples with $S=\{2,q\}$},
Int. J. Number Theory~\textbf{11} (2015), 849--868.
\href{https://doi.org/10.1142/S1793042115500475}{\textsc{doi}\,\texttt{10.1142/S1793042115500475}}.

\bibitem{Luca}
F.~Luca,
\emph{Diophantine $\mathcal{S}$-quadruples with two primes which are twin},
Acta Math. Hungar.~\textbf{159} (2019), 589--602.
\href{https://doi.org/10.1007/s10474-019-00942-5}{\textsc{doi}\,\texttt{10.1007/s10474-019-00942-5}}.

\bibitem{Z19}
V.~Ziegler,
\emph{On the existence of $S$-Diophantine quadruples},
Glas. Mat. Ser. III~\textbf{54} (2019), 279--319.
\href{https://doi.org/10.3336/gm.54.2.03}{\textsc{doi}\,\texttt{10.3336/gm.54.2.03}}.

\bibitem{Z25}
V.~Ziegler,
\emph{On the existence of $\{p,q\}$-Diophantine quadruples and quintuples},
Integers~\textbf{25} (2025), Paper No.~A92, 16~pp.
\href{https://doi.org/10.5281/zenodo.17535199}{\textsc{doi}\,\texttt{10.5281/zenodo.17535199}}.

\end{thebibliography}
\end{document}